\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,booktabs,microtype}
\usepackage[margin=1.05in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Row exchanges, worst Fourier blocks and optimal positive measurement arrays},pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\ii}{\mathrm i}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ep}{\epsilon}

\newcommand{\FR}{\mathrm F}
\allowdisplaybreaks[2]
\title[Row exchanges and worst Fourier blocks]{Row exchanges, worst Fourier blocks and optimal positive measurement arrays}
\author{Nazeeh Abdul-Hadi}
\date{December 2026}
\begin{document}
\begin{abstract}
For a real full-spark matrix we give a necessary sign condition for a square
row block to have locally maximal inverse norm under single row exchanges.
It holds for every symmetric norm on the data. A vector relaxation of
the worst inverse norm is exact. For $2m-1$ rows of length at most one,
some square block has minimum gain from Euclidean to maximum norm
at most $C m^{-5/2}$. We also bound the full spectrum of each block
in terms of the global least singular value. For positive ordered maximal
minors the condition leaves only cyclic intervals. In particular, among
square submatrices of the discrete Fourier matrix with prescribed consecutive
columns, precisely the consecutive row sets minimize the least singular
value, at every size. We determine the optimal positive array for uniformly
bounded errors in the individual coordinates, including uniqueness. The proof
compares products of singular values of a matrix of extrapolated data by
applying a cyclic inequality of Eriksson in several ranks. For Euclidean
errors we obtain exact optima under a tightness condition, in a fixed
Fourier space, and on the positive Grassmannian when the number of
additional rows is odd.
\end{abstract}
\maketitle

\section{The exchange test}\label{sec:test}
Let $2\le m<n$, and let $A$ be a real $n\times m$ matrix with rows
$a_j\T$, in which every $m$-row block $A_B$ is invertible.
We number the rows from zero. For a norm $N$ on $\R^m$ invariant under
permutations and sign changes of coordinates put
\[
 L_B=\max_{N(v)\le1}\norm{A_B^{-1}v}_2,\qquad
 \tau_N(A)=1/\max_{|B|=m} L_B .
\]
We write $\tau_p$ for the choice $N=\norm{\cdot}_p$, $1\le p\le\infty$.
Then $\tau_2$ is the minimum least singular value of a square row block.

\begin{theorem}\label{thm:exchange}
Suppose $L_B\ge L_{B-i+j}$ for all $i\in B$, $j\notin B$. Put
$Z=A_{B^c}A_B^{-1}$. There are signs $\rho_j$, $\eta_i$ such that
\[
 \sgn Z_{ji}=\rho_j\eta_i\qquad(j\notin B,\ i\in B).
\]
Every maximizing input $v$ has, up to a common sign, sign $\eta_i$
wherever $v_i\ne0$. For $\ell_\infty$ the only maximizing inputs
are $\eta$ and $-\eta$.
\end{theorem}
\begin{proof}
Take a maximizer, set $x=A_B^{-1}v$, and put $b_i=A_B^{-1}e_i$.
All $Z_{ji}=a_j\T b_i$ are nonzero by Cramer's rule. Fix $j\notin B$.
If $a_j\T x=0$, choose $v_i\ne0$. The signals
$x\pm(v_i/Z_{ji})b_i$ have data of norm one on $B-i+j$.
The mean of their squared lengths exceeds $\norm x_2^2$, a contradiction.
Thus $r_j=a_j\T x\ne0$.

Replace coordinate $i$ by a zero at $j$. This cannot increase $N$, by
averaging with a sign flip. The new signal is $x-(r_j/Z_{ji})b_i$.
By the hypothesis its length is at most $\norm x_2$. Expanding gives
\begin{equation}\label{eq:direction}
 2\langle x,b_i\rangle r_j Z_{ji}\ge r_j^2\norm{b_i}_2^2>0 .
\end{equation}
This gives the factorization with signs of $r_j$ and
$\langle x,b_i\rangle$. Flipping a nonzero $v_i$ within $B$ gives
$\norm{x-2v_i b_i}_2\le\norm x_2$ and hence
$v_i\langle x,b_i\rangle>0$. The factorization is unique up to a
simultaneous reversal. Finally, for the cube every coordinate must be
saturated, since the squared length is strictly convex along each
coordinate line.
\end{proof}

In the terminology of hyperplane arrangements, the sign test says
that the hyperplanes of $B$ bound a simplicial chamber. Indeed take
coordinates $\eta_i a_i\T x$. The test places all other hyperplanes
outside the open positive orthant in these coordinates. Conversely,
avoiding its interior requires every exterior row to have coefficients
of one sign. For background on arrangements see \cite{OM}. The test is
necessary and need not specify the worst block uniquely.

\begin{corollary}\label{cor:hull}
For the cube, take all $B$ passing the sign test and one corresponding
$\eta_B$ for each. Then
\[
 \operatorname{conv}\bigcup_{|B|=m} A_B^{-1}[-1,1]^m
   =\operatorname{conv}\{\pm A_B^{-1}\eta_B:B\text{ passes}\}.
\]
For any $N$ as above one can restrict the left hand side with $[-1,1]^m$
replaced by the unit ball of $N$ to passing blocks and their two indicated
closed orthants.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:exchange} after an invertible column transformation.
The sign test does not change. Thus for every positive definite matrix $G$
the maximum of $x\T Gx$ agrees on the proposed generating sets. Let
$G$ tend to $uu\T$ for any $u$. The symmetric compact convex hulls
have identical support functions.
\end{proof}

At $n=2m-1$ a second interpretation is
\begin{equation}\label{eq:amplitude}
 \tau_p(A)=\inf_{x\ne\pm y}
 \frac{\norm{\abs{Ax}-\abs{Ay}}_p}
 {\min(\norm{x-y}_2,\norm{x+y}_2)} .
\end{equation}
Indeed each absolute coordinate of the difference is the smaller of the
absolute coordinates of $A(x-y)$ and $A(x+y)$. One choice occurs at least
$m$ times. For the reverse bound take $x-y$ to be a unit minimizing direction
on a worst block, and $x+y$ a unit vector annihilated by its complement.
Balan and Wang \cite[Conjecture 5.1]{BW} ask whether for arbitrary real
arrays with maximum row length one, $\tau_2\le C\beta^m$ at this count
for absolute $C>0$, $0<\beta<1$. Since
$\tau_\infty\le\tau_2\le\sqrt m\,\tau_\infty$, either score gives the same
exponential question. The sign test applies without any positivity assumption.
The exact optimizations below require further structure and leave the
unrestricted conjecture open.

\subsection{Exactness for vector data}

There is a related rank constraint even if data are vectors of
arbitrarily high dimension. For a matrix $V$ with rows $v_i\T$
define $N_{\rm row}(V)=N((\norm{v_i}_2)_i)$. Write
$\norm{\cdot}_{\FR}$ for the Frobenius norm.

\begin{theorem}\label{thm:vector}
For any number $d\ge1$ of data columns,
\[
 \max_{|B|=m}\max_{\substack{V\in\R^{m\times d}\\N_{\rm row}(V)\le1}}
 \norm{A_B^{-1} V}_{\FR}=\max_{|B|=m} L_B .
\]
Every maximizing $V$ has rank one. The same rank conclusion holds for
every block attaining a local maximum of the vector problem under one
row exchange and every maximizing $V$ there.
\end{theorem}
\begin{proof}
Fix such a block and input, and let $X=A_B^{-1}V$, $b_i=A_B^{-1}e_i$,
$G=(\langle b_i,b_j\rangle)_{i,j\in B}$. Put $I=\{i:v_i\ne0\}$.
With all lengths held fixed, maximizing over the direction of $v_i$
gives
\[
 X\T b_i=d_i v_i,\qquad d_i\ge G_{ii}>0\quad(i\in I).
\]
Indeed the other terms in $X\T b_i$ sum to a nonnegative multiple
of $v_i$ by the linear maximization on a sphere. Thus for
$D=\diag(d_i:i\in I)$ we have $G_{I,I}V_I=DV_I$.

Choose any $j\notin B$. Write $q_i=a_j\T b_i$ and
$r=X\T a_j=\sum_i q_i v_i$. Replacing $i$ by $j$ and taking data
$\pm v_i$ there gives candidates $X+b_i(\pm v_i-r)\T/q_i$ for the
neighboring block. The average of their squared norms gives
\[
 G_{ii}(\norm r_2^2+\norm{v_i}_2^2)
 \le 2 q_i d_i \langle r,v_i\rangle\qquad(i\in I).
\]
In particular $r\ne0$. Divide by $d_i$ and sum. The right side becomes
$2\norm r_2^2$, so $\tr(D^{-1/2}G_{I,I}D^{-1/2})<2$.
This positive definite matrix has eigenvalue one on the
column space of $D^{1/2}V_I$. The space therefore has dimension one.
Factoring out the common unit direction reduces the norm to the
scalar problem. The reverse inequality uses a single data column.
\end{proof}

For $N=\norm{\cdot}_\infty$, this gives an exact semidefinite
relaxation when maximized over the square blocks, namely
\begin{equation}\label{eq:sdp}
 \tau_\infty(A)^{-2}
   =\max_{|B|=m}\max_{\substack{Y\succeq0\\Y_{ii}=1}}
      \tr\big((A_B A_B\T)^{-1}Y\big).
\end{equation}
Indeed the diagonal constraints impose unit row lengths on a factor
$Y=VV\T$, and at a maximum all bounds on lengths are saturated by
strict convexity in one row. This relaxation for an individual matrix
is the positive semidefinite Grothendieck relaxation \cite{Groth}.
A fixed block can have a gap. For example the positive definite matrix
$G=4I_3-\mathbf1\mathbf1\T$ gives maximum 11 on signs and 12 with
unit vectors forming an equilateral triangle centered at zero. Any
invertible realization of $G=(A_B A_B\T)^{-1}$ can be extended by a
generic fourth row. The maximization over blocks in \eqref{eq:sdp}
still has exponentially many choices at the critical count.

\section{Power bounds for arbitrary real arrays}\label{sec:power}

In this section assume $\max_i\norm{a_i}_2\le1$ and put
$N_0=n-m+2$, $D_0=\min(m,N_0)$. Absolute constants are denoted by
$C,c$ and may change from line to line.

\begin{theorem}\label{thm:power}
For all $1\le p\le\infty$ one has
\begin{equation}\label{eq:allp}
 \tau_p(A)\le \frac{C m^{1/p}}{m N_0\sqrt{D_0}} .
\end{equation}
In particular at $n=2m-1$ the bound is $C m^{-5/2+1/p}$.
\end{theorem}

The Euclidean case has the inverse-square order of \cite{IS}.
The maximum-norm bound gains another factor $\sqrt m$. We use angular
coordinates as in \cite{IS}, with a maximal inequality for a sum of
square roots and logarithmic averaging of the successive projected
lengths. It suffices to prove \eqref{eq:allp} at $p=\infty$ by norm
comparison.

\subsection{A maximal inequality}
For nonnegative bounded functions $g_1,\ldots,g_k$ on the circle
with normalized length measure, denote the maximal average over arcs
containing the argument by $\mathcal M$.

\begin{lemma}\label{lem:angular}
If $\sum_l g_l\le L$ almost everywhere, then
\[
 \int\left(\sum_{l=1}^k\sqrt{\mathcal M g_l}\right)^2\le C k L .
\]
\end{lemma}
\begin{proof}
Use first a nested dyadic grid and levels $0,\ldots,J$, starting with
the whole circle. Denote averaging at level $j$ by $E_j$ and set
\[
 S_j=\sum_l\sqrt{\max_{0\le h\le j} E_h g_l},\qquad S_{-1}=0 .
\]
In any cell of level $j$, the fraction where some average of $g_l$
at levels $j$ through $J$ exceeds $t$ is at most
$\min(1,E_jg_l/t)$, by taking the first cells of exceedance. Integrating
the bound at $t=u^2$ in $u>0$ yields
\[
 E_j(S_J-S_{j-1})\le2\sum_l\sqrt{E_jg_l}\le2\sqrt{kL}.
\]
Multiply by the nonnegative level-$j$ increment $S_j-S_{j-1}$ and
integrate. Summing in $j$ gives
$\int S_J^2\le4\sqrt{kL}\int S_J\le8kL$, by the expansion in
increments. Pass to all levels by monotone convergence.

Now shift the entire grid by a uniform translation. An arc of
length $u\le1/2$ lies inside a cell of length between $2u$ and $4u$
with probability at least $1/2$, by choosing a dyadic length in
that range. Use the whole circle for longer arcs. Thus the square
root of any such average at a point is at most four times the mean
over shifts of the square root of the dyadic maximal function there.
Take the supremum, sum in $l$ and use Jensen's inequality.
\end{proof}

\subsection{Angular averaging at the last two ranks}
Write $L=1/\tau_\infty(A)$. We have $L\ge m$. Indeed take a block
of minimum absolute determinant. Each exterior row has all its
coefficients of magnitude at least one in this basis. Testing the
inverse on their signs and using the row norm bound proves the claim.

Choose $H$ of size $m-2$. In its two-dimensional orthogonal complement
the projected rows outside $H$ give $N_0$ distinct projective directions.
For $i\notin H$ set $J=H+i$ and let $\delta_{J,i}$ be the smallest
angle to another direction, so $\sum_{i\notin H}\delta_{H+i,i}\le\pi$.
Let $r_{J,i}$ be the projected length of row $i$. Choose a unit normal
$x_J$ to the rows of $J$ and for each $k\in J$ put
\[
 U_{J,k}=\max_{j\notin J}|(A_{J+j}^{-\mathsf T}x_J)_k|,
 \qquad
 P_J=\left(\sum_{k\in J}\sqrt{1+U_{J,k}}\right)^2 .
\]
Expressing a normal to the projection of row $i$ in a planar basis
of projections $i,j$ gives
\begin{equation}\label{eq:cot}
 U_{J,i}=\cot(\delta_{J,i})/r_{J,i}.
\end{equation}

\begin{lemma}\label{lem:lift}
For each $H$ we have $\sum_{i\notin H}\delta_{H+i,i}P_{H+i}\le C m L$.
\end{lemma}
\begin{proof}
Orient the projected unit vectors as $u_i=(\cos\theta_i,\sin\theta_i)$,
using signed copies at $\theta_i+\pi$. Resolve
$a_i/r_{J,i}=u_i+A_H\T f_i$ in these coordinates with signs chosen
consistently. For any two directions let $W_{ij}$ send their unit
vectors to $f_i,f_j$. On the plane its negative gives the coefficients
on $H$ in the basis $H+i+j$. These coefficients have one-norm at
most $L$ for a unit argument, by duality of the inverse norm.
In particular $\norm{f_i}_1\le L$ and
$\norm{f_i-f_j}_1\le L|\theta_i-\theta_j|$.

Interpolate $f_i$ linearly between successive angles, continuing
antipodally. The coordinatewise absolute derivatives $g_k$ are
$\pi$-periodic and sum to at most $L$. For $k\in H$ the normal
coefficient at $i$ is, up to sign, the $k$-th coordinate of
\[
 \frac{f_j-\cos(\theta_j-\theta_i) f_i}{\sin(\theta_j-\theta_i)}
\]
for an appropriate choice of $j$ and representative at distance
at most $\pi/2$. Its absolute value is at most $|(f_i)_k|$ plus
$\pi/2$ times the average of $g_k$ over the intervening arc.
For any $\theta$ within distance $\delta_{J,i}/2$ of $\theta_i$,
that average is at most twice $\mathcal M g_k(\theta)$, by extending
the arc to contain $\theta$. Thus throughout the latter neighborhood
\[
 P_{H+i}\le C\left(mL+
   \left(\sum_{k\in H}\sqrt{\mathcal M g_k(\theta)}\right)^2\right).
\]
Here we used $U_{J,i}\le L$, Cauchy--Schwarz on $\sum_k\sqrt{|(f_i)_k|}$
and $m\le L$. The neighborhoods have disjoint interiors. Integrate
and use Lemma~\ref{lem:angular}.
\end{proof}

Choose a uniform $H$ and then a uniform exterior $i$. Equivalently
$J$ is uniform and $i$ uniform in $J$. Abbreviate
$\delta=\delta_{J,i}$, $r=r_{J,i}$. Jensen's inequality and
arithmetic-geometric mean within each $J$ give
\[
 \log(CmL/N_0)
 \ge \mathbb E\log(\delta P_J)
 \ge 2\log(m-1)+\mathbb E\log(\delta(1+U_{J,i})).
\]
For $\delta\le\pi/3$, the product inside the last logarithm is at
least $1/(2r)$ by \eqref{eq:cot}, and otherwise it is at least one.
Consequently
\begin{equation}\label{eq:flag}
 L\ge c m N_0\,\exp\big(\mathbb E[\mathbf1_{\{\delta\le\pi/3\}}
                                            \log(1/r)]\big).
\end{equation}

\subsection{The logarithms of successive lengths}
Order $H$ uniformly. Project off its rows in that order, tracking
row $i$ from initial dimension $m$ to dimension two. In dimension
$d\ge3$ write $c_d$ for the inner product of the current unit
directions of row $i$ and the next row to be removed. Each step
multiplies the length by $\sqrt{1-c_d^2}$. In particular
$\log(1/r)\ge\frac12\sum_{d=3}^{D_0}c_d^2$.
The ordered removals followed by $i$ form a uniform sample without
replacement. Conditional only on the prefix of already removed indices,
the tracked index and the next removal thus form a uniform ordered pair
of distinct remaining indices. For $N_d=n-m+d$ unit vectors
in dimension $d$ the mean squared inner product of distinct vectors
is at least $1/d-1/(N_d-1)$, by squaring the sum of their outer
products and using the trace bound. Also
$\Pr(\delta>\pi/3)\le3/N_0$. Hence
\[
 \mathbb E[\mathbf1_{\{\delta\le\pi/3\}}\log(1/r)]
 \ge \frac12\sum_{d=3}^{D_0}
 \left(\frac1d-\frac1{N_d-1}-\frac{3}{N_0}\right)
 \ge \tfrac12\log D_0-C .
\]
Together with \eqref{eq:flag} this proves Theorem~\ref{thm:power}.
This proof uses no independence of successive angles.

\subsection{A restriction on every square spectrum}
Write $\sigma_1(B)\le\cdots\le\sigma_m(B)$ for the singular values
of $A_B$ in \emph{increasing} order.

\begin{proposition}\label{prop:tail}
For $n\ge2m-1$, every $m$-set $B$ satisfies
\[
 \sigma_j(B)\ge c j^2 \tau_2(A)\quad(1\le j\le m),\qquad
 |\det A_B|\ge c^m(m!)^2\tau_2(A)^m .
\]
The conclusion requires no upper bound on the row lengths.
\end{proposition}
\begin{proof}
For $1\le r\le m-2$, fix any $r$ rows outside $B$ and take a matrix
$V$ with orthonormal columns spanning their kernel. Put $Y=A_B V$.
Each $(m-r)$-row block of $Y$ has least singular value at least
$\tau_2(A)$, by restoring the $r$ rows. By the inverse-square
estimate in its volume-ratio form \cite[Section 4]{IS},
\[
 \tau_2(A)^{-2}\ge c (r+2)r^2
             \frac{e_2(K)}{\tr K},\qquad K=(Y\T Y)^{-1},
\]
where $e_2$ sums pairwise products of eigenvalues. Indeed the ratio of
elementary symmetric functions of $Y\T Y$ at orders $m-r-2,m-r-1$
is $e_2(K)/\tr K$. Since
$2e_2(K)\ge(\tr K)(\tr K-\norm K_2)$, eigenvalue interlacing for the
compression by $V$ gives
\[
 \sum_{l=r+2}^m \sigma_l(B)^{-2}
 \le\tr K-\norm K_2\le C\tau_2(A)^{-2}/r^3 .
\]
For $j\ge4$ take $r=\lfloor j/2\rfloor$ and keep the terms through
$j$. For the first three indices the definition suffices after decreasing
$c$. Take the product to obtain the second assertion.
\end{proof}

In particular a family with $\tau_2(A)\ge c_0 m^{-2}$ would have
every absolute maximal minor bounded below by $\exp(-C_{c_0}m)$.
This necessary condition alone does not rule out such a family.

\section{Intervals and the Fourier matrix}\label{sec:interval}

Call $A$ positive if its ordered maximal minors are strictly positive.
An interval is a set of consecutive indices in $\Z/n\Z$, including those
which wrap around. For integer indices use the continuation
$a_{j+n}=\ep a_j$ with $\ep=(-1)^{m-1}$. Ordered maximal minors on any
$n$ successive sites stay positive. Indeed moving $l$ rows through the cut
gives sign $(-1)^{l(m-l)}\ep^l=1$.

\begin{theorem}\label{thm:interval}
For a positive matrix the blocks passing the sign test are precisely
the intervals. Every local maximum under one exchange is an interval.
If the rows are real forms of consecutive centered Fourier modes with
symmetric positive weights on an equally spaced grid, the global maxima
are precisely the intervals, for every symmetric data norm.
\end{theorem}
\begin{proof}
For an interval place the cut at its start. By Cramer's rule each exterior
coefficient at local index $i$ has sign
$s_i=(-1)^{m-1-i}$, $0\le i<m$. For a noninterval take two exterior
indices in different gaps. There are selected indices on both arcs between
them. The ratio of the coefficient signs of the two exterior rows changes
sign between the two groups of selected indices. Indeed the sign is given
by the parity of the number of selected indices strictly between the
replaced row and the incoming row. Hence no factorization is possible.

For the Fourier assertion write $b=(m-1)/2$ and set
\[
 F_{jl}=\exp(2\pi\ii(j-b)(l-b)/n),\quad
 H(w)=F\diag(\sqrt{w_l}),\quad
 0\le j<n,\quad 0\le l<m .
\]
With $w_l=w_{m-1-l}>0$ a unitary change to real sine and cosine
pairs gives the stated real form. The Vandermonde formula cancels
the row phases and leaves a fixed factor times a product of positive
chord lengths for each ordered minor. Choose the column orientation
to get positivity. The signed shift of the rows acts by a common
orthogonal change of coordinates. Thus all intervals give the same value.
\end{proof}

\begin{corollary}\label{cor:dft}
Fix $m$ consecutive columns of the complex $n$-point discrete Fourier
matrix. Among the $m$-row selections the least singular value is minimized
exactly on intervals.
\end{corollary}
\begin{proof}
Diagonal unitary factors and a common normalization reduce the question
to the equal-weight real form. The complex and real least singular values
of a real matrix agree. Apply Theorem~\ref{thm:interval} for $p=2$.
\end{proof}

Barnett \cite{Ba} studied exponential ill-conditioning of contiguous
blocks. Shah and Urschel \cite{SU} determined exponential rates, including
bounds for other row sets. The earlier analysis \cite{Pos} gives a
quantitative separation from nonintervals when $n$ is sufficiently
large and $m/n$ stays away from zero and one. Here the statement about
minimizers holds in every size. It concerns square blocks and the least
singular value. The largest singular value can also depend on the row set.

\section{Exact designs in the positive class}\label{sec:positive}

For the rest of the paper put $I_h=[h,h+m)$ on the integer grid,
$I=I_0$, $V=F_I^{-1}$, and introduce the row vector
\[
 h_*=(\exp(\ii\pi(l-b)))_{l=0}^{m-1},
 \qquad v=h_*V,\qquad c_i=|v_i|,\quad T_p'=\norm{v}_p .
\]
The entries of $v$ are the real interpolation coefficients evaluating at
the point antipodal to the interval center. Its position is $b+n/2$,
possibly between grid sites. The Vandermonde formula with the additional
point gives $\sgn v_i=s_i$ as in Theorem~\ref{thm:interval}.

\begin{theorem}\label{thm:designs}
Use the budget $\sum_j\norm{a_j}_2^2\le n$. The following exact values
hold also under the stronger constraint $\max_j\norm{a_j}_2\le1$.
\begin{enumerate}
\item For positive $A$ with $A\T A$ scalar, equal weights $w_l=1/m$
maximize $\tau_2$ for every $m,n$.
\item In the real column space of $F$, the maximum of $\tau_2$ is
$1/T_2'$, achieved by
\begin{equation}\label{eq:w2}
 w_l=\frac{(h_*)_l(Vv\T)_l}{(T_2')^2}.
\end{equation}
For odd $n-m$ this is the maximum over all positive arrays.
\item Over all positive arrays the maximum of $\tau_\infty$ is $1/T_1'$,
achieved by the weights
\begin{equation}\label{eq:winf}
 w_l=c_l/T_1'.
\end{equation}
The maximizing Gram matrix $AA\T$ is unique.
\end{enumerate}
\end{theorem}

If a signed permutation brings the array into the positive class these
results apply in that order. At $n=2m-1$ part 2 covers even $m$ for
the positive class. With two extra rows the value in part 2 holds by
a separate argument \cite{Pos}. The proof of part 3 will use all
centered Fourier bands of dimension at most $m$ having the parity of $m$.

\subsection{Cyclic comparison}
For $1\le k<n$ let $Q_k$ have orthonormal real columns obtained from
the $k$ centered Fourier modes by pairing and scaling. Choose the positive
orientation. Their span is the cyclic positive plane studied in \cite{Karp}.
For a positive $n\times k$ matrix $X$ write $p_R(X)=\det X_R$ in increasing
order and $p_R^*=p_R(Q_k)$. Denote cyclic geometric mean by
$\mathcal G_t f(t)=(\prod_{t=0}^{n-1}f(t))^{1/n}$.

\begin{lemma}[Eriksson \cite{Er}]\label{lem:cyclic}
For every $k$-set $R$ and $k$-interval $J$,
\[
 \mathcal G_t\frac{p_{R+t}(X)}{p_{J+t}(X)}\ \ge\ \frac{p_R^*}{p_J^*}.
\]
\end{lemma}
\begin{proof}
We give the argument since it will also be used to preserve positivity
along paths. Let $x_R=\mathcal G_t p_{R+t}(X)/p_R^*$, noting that $p_R^*$
is unchanged by rotation. If $R$ is a noninterval, the sets $R$ and
$R+1$ differ at the starts of runs in $R$ and the sites just after
their ends. These two sets of exclusive indices alternate. For a start
$a$ the basis exchange identity gives
\[
 p_R p_{R+1}
   =\sum_{d\in(R+1)\setminus R}p_{R-a+d}\,p_{(R+1)-d+a}.
\]
Expand row $a$ in the other basis. The parity of the two reordering
signs counts exclusive sites strictly between $a$ and $d$, an even
number. The identity holds also for $Q_k$. Divide by the left side
for $Q_k$ and take geometric means over rotations. By H\"older's
inequality $x_R^2$ dominates a weighted average of
$x_{R-a+d} x_{(R+1)-d+a}$ with strictly positive weights.
At a minimum every successor is minimal. Select the start of a shortest
run and the site just after a different run. In $R-a+d$ the number
of runs decreases or a shortest run becomes shorter. Descent reaches
an interval. All intervals have the same $x_J$.
\end{proof}

\begin{lemma}\label{lem:path}
Along a continuous path starting at a positive matrix of rank $k$,
strict positivity of all interval minors ensures positivity of all
maximal minors. Every positive matrix is connected to $Q_k$ by such
a path, allowing a right change of basis of positive determinant.
\end{lemma}
\begin{proof}
A first vanishing minor contradicts Lemma~\ref{lem:cyclic} by continuity,
since the geometric mean of the interval minors remains positive.
For the second assertion, let $T$ be the signed forward shift
$(Tz)_j=z_{j+1}$ with $z_n=(-1)^{k-1}z_0$. Write $L=T+T\T$,
$Q=Q_k$. The leading $k$ eigenvectors of $L$ span the centered band,
with a strict gap to the next eigenvalue, by the cosine formula.
The determinant of $Q\T X$ is positive by Cauchy--Binet. The path
\[
 e^{tL}X(Q\T X)^{-1}e^{-tQ\T LQ},\qquad 0\le t<\infty ,
\]
converges to $Q$ by the gap. The maximal minors of $e^{tL}X$
stay positive. Indeed their derivatives are sums over single adjacent
row moves into vacant sites, by multilinearity. A move through the cut
has positive sign after reordering. This linear system with nonnegative
entries preserves strict positivity by the exponential series.
The two right factors have positive determinant.
\end{proof}

\subsection{Euclidean errors}
For equal weights put $H=H(1/m,\ldots,1/m)$ in real form. For positive
$A$ form the exterior interpolation matrices $C_h$ from $I_h$ to
$[h+m,h+n)$, using the signed continuation. After multiplying column $i$
by $s_i$ they are entrywise positive. Their arithmetic average after these
sign changes dominates the corresponding matrix for $H$ entrywise, by
Cramer's rule, arithmetic-geometric mean and Lemma~\ref{lem:cyclic}.

Suppose $A\T A=\lambda I_m$. We have $\lambda\le n/m$ and
\[
 \norm{A_{I_h}^{-1}}_2^2=(1+\norm{C_h}_2^2)/\lambda
\]
by evaluating the full frame on the inverse. Here and below the matrix
$2$-norm is the Euclidean operator norm. This norm is convex and
increases strictly under any nonzero entrywise increase of a strictly
positive matrix, by testing positive top singular vectors. Thus some
interval gives at least the harmonic inverse norm. Equality is attained
by $H$ by Theorem~\ref{thm:interval}. Equality requires every averaged
entry to equal its harmonic counterpart and consequently every rotated
entry to agree by equality in arithmetic-geometric mean. Already $C_0$
determines the column space, and tightness and the budget now determine
$AA\T$. This proves part 1 of Theorem~\ref{thm:designs}.

For part 2 suppose first that $A$ has the column space of $F$,
using complexification. Write $A=FP$ for an invertible $P$.
The virtual row at the antipode of $I_h$ is $h_* D_h P$, where
$D_h=\diag(\exp(2\pi\ii h(l-b)/n))$. It is real and equals $v A_{I_h}$.
The $n$ virtual rows have the same total squared length as $A$ by
Fourier orthogonality. Their lengths are all at least
$\tau_2(A)T_2'$, so $\tau_2(A)\le1/T_2'$.

For odd $n-m$ we have $a=b+n/2\in\Z$. The same upper bound holds
for all positive $A$ because
\[
 \frac{1}{\tau_2(A)^2}
 \ \ge\ \frac1n\sum_{h=0}^{n-1}
        \norm{a_{a+h}\T A_{I_h}^{-1}}_2^2
 \ \ge\ \norm v_2^2 .
\]
The first inequality uses the budget and the second follows from the
entrywise comparison above. Equality implies $a_{a+h}\T=v A_{I_h}$
for every $h$ by equality in the arithmetic-geometric means.
This forces the harmonic column space. In the signed Fourier basis,
a mode with step $\theta$ satisfying $e^{\ii n\theta}=\ep$ can occur
only if $|\sum_i v_i e^{\ii i\theta}|=1$. At the $m$ band steps
$\theta_l=2\pi(l-b)/n$, the centered sum
$\sum_i v_i e^{\ii(i-b)\theta_l}$ equals $(h_*)_l$, a fixed unit
phase times $s_l$, by symmetry of $F_I$. On every other grid site
its modulus is strictly larger than one. Indeed its value there is an
extrapolation of these alternating data, with modulus equal to the
sum of absolute interpolation coefficients. This sum exceeds one by
the strict triangle inequality applied to the equal-length, pairwise
nonparallel harmonic rows in that representation.

To verify attainment set $D_s=\diag(s_i)$. The matrix $F_I$ is symmetric,
and $F_I F_I^*=F_I^* F_I$ is real, by the centered geometric sum. Thus
\[
 VV^*=V^*V=\frac{1}{n}(I_m+C_0\T C_0)
\]
where $C_0$ here is the harmonic exterior interpolation matrix. This
follows by applying $F$ to $V$ and using $F^*F=nI_m$.
Consequently $D_s VV^*D_s$ is strictly positive entrywise. Since
$Vv\T=VV^*h_*^*$, \eqref{eq:w2} gives strictly positive weights
of sum one. They are symmetric under reflection of the indices, by
complex conjugation and reversal. With $W=\diag(w_l)$, the matrix
$D_sW^{-1/2}VV^*W^{-1/2}D_s$ has the positive eigenvector with entries
$\sqrt{w_l}$ and eigenvalue $(T_2')^2$. This is its largest eigenvalue
by the positive matrix theorem, or by conjugating to constant row sums.
Hence $\norm{W^{-1/2}V}_2=T_2'$. Theorem~\ref{thm:interval} verifies
all row selections.

At equality the virtual rows have unit length and $v$ is a left
least singular direction on every interval. Thus
$A_{I_h} A_{I_h}^* v\T=v\T/(T_2')^2$, or
\[
 PP^* D_h^* h_*^*=D_h^* Vv\T/(T_2')^2 .
\]
The vectors on the left after $PP^*$ span the full space by Fourier
orthogonality, so $PP^*=W$. This also gives uniqueness of the row Gram
matrix in each assertion of part 2.

\section{Uniform errors and a product inequality}\label{sec:uniform}

For a positive array $A$ set
\[
 u_j=A_{I_j}^{-1}s,\qquad z_j=u_j+u_{j+1},\qquad
 M=AU\T,\qquad K=AZ\T ,
\]
where $s$ is a column, and $U,Z$ have rows $u_j\T,z_j\T$.
These sequences use the same signed continuation as $A$. Both $M$
and $K$ are invariant under right changes of basis of $A$. Write
$M_0,K_0$ for their values on the harmonic plane $Q_m$. If
$\sigma_i$ are the singular values in decreasing order starting at one,
we will prove
\begin{equation}\label{eq:products}
 \prod_{i=1}^k\sigma_i(M)\ \ge\
 \prod_{i=1}^k\sigma_i(M_0)\qquad(1\le k\le m).
\end{equation}
The passage from $M$ to $K$ turns extrapolated alternating data into
vectors with $m-1$ prescribed consecutive zeros.

\subsection{The harmonic values}
For $A=F$ the same basis-invariant expressions give the columns of
$M_0$ as $FD_j^* Vs$. In particular $M_0$ acts diagonally in the signed
Fourier basis, vanishing off the centered band and with singular values
$n|(Vs)_l|=n c_l$ on it. Indeed $s$ is a fixed unit phase times $h_*^\mathsf T$
and $V$ is symmetric. Moreover $c_l$ is symmetric and nonincreasing
as $|l-b|$ increases. To see this, the chord formula gives
\[
 c_l=\frac{C}{\cos((l-b)\delta)
            \prod_{r=1}^l 2\sin(r\delta)
            \prod_{r=1}^{m-1-l}2\sin(r\delta)},\qquad \delta=\pi/n
\]
with $C>0$ independent of $l$. For $0\le l<b$, the sign of
$c_{l+1}-c_l$ is the sign of
\begin{align*}
 &\sin((m-1-l)\delta)\cos((l-b)\delta)
   -\sin((l+1)\delta)\cos((l+1-b)\delta)\\
 &\hspace{30mm}=\cos((b+1)\delta)\sin((2b-2l-1)\delta)\ \ge0 .
\end{align*}
Thus for $k\le m$ of the parity of $m$, the centered band $Q_k$ is a
leading right singular space of $M_0$.

\subsection{Consecutive zeros}
The vector $z_j$ annihilates all rows with indices in $[j+1,j+m)$.
Furthermore
\[
 d_j=\ep a_j\T z_j
 =1+\sum_{i\in I_{j+1}}
 \frac{p_{I_{j+1}-i+j}(A)}{p_{I_{j+1}}(A)}>0 .
\]
This follows by extrapolating to the left, where the sign at local
position $l$ is $(-1)^l=\ep s_l$. Hence
$\mathcal G_j d_j\ge d_*$, the harmonic value, by H\"older's inequality
and Lemma~\ref{lem:cyclic}.

\begin{lemma}\label{lem:consecutive}
The matrix $Z$ is positive. For $1\le k\le m$ with $k\equiv m\bmod 2$,
a $k$-interval $R$ and any $k$-set $J$, we have
\[
 \det K_{R,J}\ge0,\qquad
 \mathcal G_t \det K_{R+t,J+t}\ \ge\ \det (K_0)_{R,J}.
\]
\end{lemma}
\begin{proof}
For a length $m$ interval $I_j$, the matrix $A_{I_j}Z_{I_j}\T$
is upper triangular with diagonal $\ep d_i$ for $i\in I_j$.
Its determinant is positive. On the harmonic plane the $z_j$ are
rotates of $z_0$ under the same orthogonal column action as the
$a_j$. Consequently the columns of $Z$ lie in the harmonic band.
The positive interval determinants ensure full rank and positive
orientation, so all its maximal minors are positive there. Follow the
path of Lemma~\ref{lem:path} back to $A$. A positive right change of
basis of $A$ acts on $Z$ by the inverse transpose and preserves the
maximal minor signs. Since every interval determinant stays positive,
the lemma applies to $Z$ as well.

Write $R=[r,r+k)$ and $D=[r+k-m,r)$. Every column of $K$ indexed by
$D$ vanishes on $R$. If $J$ avoids $D$ then
\begin{equation}\label{eq:complement}
 \det K_{R,J}=
 \left(\prod_{i\in R}d_i\right)
 \frac{p_{D\cup J}(Z)}{p_{D\cup R}(Z)} .
\end{equation}
Indeed express the rows $Z_J$ in the basis $Z_{D\cup R}$ and apply
$A_R$. The first $m-k$ coefficient columns drop out, and the determinant
on the last $k$ columns is the displayed ratio by basis change.
The determinant of $A_R Z_R\T$ is $\ep^k\prod_{i\in R}d_i$ with
$\ep^k=1$. Use the cyclic order starting with $D$ for both sets.
In each $k$-row or $k$-column list a cyclic reordering through the cut
has its sign cancelled by the continuation because $(-1)^{k-1}=\ep$.
This proves the formula in ordinary increasing order. Apply
Lemma~\ref{lem:cyclic} in rank $m$ to $Z$ and the inequality for
$\mathcal G_j d_j$. At the harmonic point $Z$ has the harmonic column
space, so all the comparison ratios are the stated ones.
\end{proof}

\subsection{Comparison in the smaller ranks}
For a matrix $E$ with $k$ columns put
$\vol(E)=\det(E\T E)^{1/2}$. We use $T$ now for the shift with sign
$\ep$. For $k\equiv m\bmod2$, $1\le k\le m$, put $B=K Q_k$.
For any length $k$ interval $R$, Cauchy--Binet gives
\[
 p_R(B)=\sum_{|J|=k}\det K_{R,J}\,p_J(Q_k)>0,
\]
since $J=R$ contributes strictly. By H\"older's inequality and
Lemma~\ref{lem:consecutive},
\[
 \mathcal G_t p_{R+t}(B)\ge p_R(K_0 Q_k).
\]
Here we relabel the summation sets by $J+t$, using cyclic invariance
of the Fourier minors.

Since $K_0=M_0(I_n+T\T)$, the matrix $K_0 Q_k$ has the column space of
$Q_k$. Indeed none of the centered modes used has shift eigenvalue $-1$.
Its orientation is positive by the interval computation. The path
argument of Lemma~\ref{lem:path}, now starting at $K_0 Q_k$, proves
positivity of $B$. A second application of Lemma~\ref{lem:cyclic}, this
time in rank $k$, gives for \emph{every} $k$-set $J$
\[
 \mathcal G_t p_{J+t}(B)
 \ge \frac{p_J(Q_k)}{p_R(Q_k)}\,p_R(K_0 Q_k)
 =p_J(K_0 Q_k).
\]
Summing squares and using arithmetic-geometric mean within each orbit
gives $\vol(KQ_k)\ge\vol(K_0 Q_k)$. Now $K=M(I_n+T\T)$, so the same
inequality holds with $M,M_0$ after dividing by the absolute determinant
of $I_n+T\T$ on the centered $k$-band. By the singular value decomposition,
\[
 \prod_{i=1}^k\sigma_i(M)\ \ge\ \vol(MQ_k)
 \ \ge\ \vol(M_0Q_k)=\prod_{i=1}^k\sigma_i(M_0).
\]
In particular $M$ has rank $m$. For the omitted parities take logarithms.
The partial sums for $M$ are concave in $k$, including the value zero
at $k=0$. The partial sums for $M_0$ interpolate linearly at all
omitted indices by the equal pairs of singular values. This proves
\eqref{eq:products}.

\subsection{The uniform optimum and equality}
The product inequalities imply
$\norm M_*=\sum_i \sigma_i(M)\ge\norm{M_0}_*=n T_1'$, with equality
only for identical singular values. For completeness, for a decreasing
list of logarithms $x_1,\ldots,x_m$, the sum $\sum_i(x_i-t)_+$ is the
maximum of the partial sums minus $kt$, over $0\le k\le m$. Integrating
this function against $e^t\dd t$ gives $\sum_i e^{x_i}$. Equality of
integrals requires equality of the continuous functions and hence of
the lists. By the singular value decomposition and Cauchy--Schwarz,
\[
 nT_1'\le\norm{AU\T}_*
 \le\norm A_{\FR}\norm U_{\FR}
 \le n/\tau_\infty(A).
\]
For $H(w)$ in \eqref{eq:winf}, Theorems~\ref{thm:exchange}
and \ref{thm:interval} give
\[
 \tau_\infty(H(w))^{-2}=\sum_l |(Vs)_l|^2/w_l=(T_1')^2 ,
\]
where the score is evaluated in the real form.

At equality the product comparison is sharp for $k=m$. In particular
$\vol(KQ_m)=\vol(K_0Q_m)$ and all maximal minors of $KQ_m$ agree with
those of $K_0Q_m$, by equality in the orbit inequalities and in
arithmetic-geometric mean. Thus $A$ has the harmonic column space and
$M=M_0$. Let $O$ be orthogonal with $\tr(O\T M)=\norm M_*$ and
$MO\T=(MM\T)^{1/2}$, given by a singular value decomposition.
Equality in the Frobenius Cauchy--Schwarz bound requires
$U=T_1'O\T A$. Hence $AA\T=(M_0 M_0\T)^{1/2}/T_1'$, proving uniqueness
and completing Theorem~\ref{thm:designs}.

\begin{remark}
The product comparison uses the zeros obtained from adjacent translates
of the alternating vector. For the Euclidean optimizing input $v$
the magnitudes usually vary, and this cancellation is unavailable.
The argument gives no general positive-class upper bound of $1/T_2'$
for even $n-m$ beyond the cases specified above.
\end{remark}

\section{Size of the uniform optimum and numerical evaluation}

Set $\rho=m/n$, $a=\pi\rho$, and
$\Psi(\rho)=(2/\pi)\int_0^{a/2}\log\cot t\dd t$.

\begin{corollary}
Under either budget of Theorem~\ref{thm:designs}, uniformly for $\rho$
in compact subintervals of $(0,1)$, the optimal positive-array score
satisfies
\[
 \max_{A\ \mathrm{positive}}\tau_\infty(A)
 \ \sim\ 2\sqrt{n\cot(a/2)}\,e^{-n\Psi(\rho)} .
\]
At $n=2m-1$ the right side is asymptotic to
$2\sqrt n\,e^{-2Gn/\pi}$ for Catalan's constant $G$.
\end{corollary}
\begin{proof}
Write $P=\prod_i2\cos((i-b)\pi/n)$ and
$D_i=\prod_{j\ne i,\ j\in I}2\sin(\pi|i-j|/n)$, $D_*=\min D_i$.
Then $c_i=P/(2D_i\cos((i-b)\pi/n))$.
The interval estimates of \cite[Section 3]{Pos} give
$P/D_*\sim e^{n\Psi(\rho)}/n$ and
\[
 D_*/D_i=(1+o(1))\exp(-\pi\cot(a/2)(i-b)^2/n)
\]
uniformly for $|i-b|\le\sqrt n\log n$, with a global upper bound
$C\exp(-c(i-b)^2/n)$ for constants $C,c>0$. The cosine in $c_i$ is
uniformly bounded away from zero and tends uniformly to one in this
central range. Summing the Gaussian on the lattice of mesh $1/\sqrt n$
gives $T_1'\sim(P/(2D_*))\sqrt{n/\cot(a/2)}$. The critical specialization
uses $\Psi(1/2)=2G/\pi$ and $\Psi'(1/2)=0$.
\end{proof}

For example, at $n=19$, $m=10$, the two positive optima without
tightness lie in the intervals
\[
 \begin{aligned}
 .0001282475846513 &\le 1/T_1'\le .0001282475846514,\\
 .0003207928821788 &\le 1/T_2'\le .0003207928821789 .
 \end{aligned}
\]
The ancillary program \texttt{exchange/weights.py 19 10} gives these
enclosures using integers. It brackets $2\cos(\pi/(2n))$ as the largest
zero of $P_n$ with $P_0=2$, $P_1=x$, $P_{k+1}=xP_k-P_{k-1}$.
On $[2-4/n^2,2]$ the polynomials for $1\le k\le n$ increase, by
$P_k(2\cos t)=2\cos(kt)$ and the sine chord bound. The left endpoint
is below the zero by $\sin t<t$ for $t>0$. Thus bisection gives
simultaneous enclosures of the positive chord factors as well.
The program uses positive products and quotients for $c_i$ and the
exterior coefficients, and encloses \eqref{eq:w2} by normalizing the
row sums of $I_m+|C_0|\T|C_0|$, with entrywise absolute values.

\end{document}